\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[pdftitle={Noncomputability of capacity in classical multiuser channels},pdfauthor={Xuyang Peng},colorlinks,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\cC}{\mathcal C}
\DeclareMathOperator{\Sym}{Sym}
\title{Noncomputability of capacity in classical multiuser channels}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
No algorithm can approximate the capacity region of a two-receiver discrete memoryless broadcast channel to within one bit per use in Hausdorff distance. Consequently there is no computable bound on the number of states needed in the stationary characterization of Salek and Smith for a prescribed accuracy. The same one-bit obstruction holds for the capacity of a strictly causal relay channel whose relay observes only independent noise, the sum capacity of a deterministic one-sided interference channel and the secrecy capacity of a four-state deterministic compound wiretap channel. All alphabets are finite and all transition probabilities are rational.

The reduction encodes a finite permutation action in the time coordinates of a code. In the broadcast problem one encoder controls both the data and the positions the channel reads. We split a public tag into two shares, each indexing a different part of an auxiliary array. Varying one share while holding the other fixed lets us isolate the information carried by the primary selections. We then use description lengths to recover a common permutation even when the selected positions depend on the data. For relaying, we arrange that every tested word has zero net delay, so a strictly causal relay can implement the action.
\end{abstract}
\tableofcontents

\section{Introduction}

Given a broadcast channel and a target accuracy, how many states does a stationary encoder need to approach the capacity region? Salek and Smith~\cite{SS} show that the regions obtained with successively larger state spaces exhaust the capacity region up to closure. Each fixed stage admits effective numerical evaluation. We show that no algorithm can tell how far to go, even when given the entire channel table. The obstruction applies to any method of approximating the region.

\subsection{Results}

All channels are classical, discrete and memoryless. For a compound channel this convention applies in each state. An instance specifies finite alphabets and one-use tables of exact rational probabilities. Alphabet sizes are part of the input. We use base-two logarithms and measure rates in bits per use. Messages are independent and uniform. The senders have no feedback and the terminals share no randomness. Except where specified, the probability of any decoding error, averaged over messages, must tend to zero. A rate $R$ requires $\liminf_n n^{-1}\log|\mathcal M_n|\ge R$ along codes of increasing lengths $n$, where $\mathcal M_n$ is the message set. For several messages the inequalities must hold simultaneously. Write $\cC(W)$ for the closure of achievable rate tuples.

\begin{theorem}\label{main}
In each of the following four problems, the set of instances satisfying $F<c$ for a supplied integer $c$ is not recursively enumerable.
\begin{enumerate}
\item\label{itm:bc} \textbf{Broadcast.} One encoder knows two private messages and each receiver wants its own message. Given a channel $W$ and positive integer weights $a,b$, take
\[
 F=F_W(a,b)=\max_{(R_1,R_2)\in\cC(W)}(aR_1+bR_2).
\]
\item\label{itm:rc} \textbf{Relay.} Take $F$ to be the capacity from one sender to one destination with one strictly causal relay. The relay input at time $i$ depends only on observations before $i$. It suffices that the observations are fresh fair bits independent of both current inputs and the past, and that the destination output is a deterministic function of the two inputs and these bits.
\item\label{itm:ic} \textbf{One-sided interference.} Two senders each know only their own message and each receiver wants the corresponding message. Take $F=\max_{\cC(W)}(R_1+R_2)$, even for deterministic outputs
\[
 O_1=f(X_1),\qquad O_2=g(X_1,X_2)
\]
with $f$ a coordinate projection.
\item\label{itm:wt} \textbf{Compound wiretap.} Take $F$ to be the secrecy capacity with four deterministic states. The sender uses private randomness without knowing the state, which stays fixed for the block. In every state $s$, the same decoder must have vanishing maximal error and the leakage $I(M;Z_s^n)$ to the eavesdropper must tend to zero.
\end{enumerate}
\end{theorem}

Thus no algorithm can list rational upper bounds with infimum $F$. Such a list would allow us to halt as soon as an upper bound fell below $c$. In the broadcast problem the ratio $a/b$ varies with the input. The proof leaves open the computability of the broadcast sum capacity $F_W(1,1)$.

\begin{corollary}\label{co:degree}
For each of the four quantities in Theorem~\ref{main}, approximation to prescribed accuracy has the Turing degree of the halting problem. Even an algorithm with fixed additive error one would suffice to decide halting. The same holds for approximation of the interference and broadcast capacity regions in Euclidean Hausdorff distance by finite rational point sets.
\end{corollary}

\begin{corollary}\label{co:salek}
There is no computable bound, in terms of a rational broadcast channel $W$ and a rational $\epsilon>0$, on the number of states $s$ sufficient for the region $\cC_s$ of Salek and Smith~\cite[Sec.~IV]{SS} to approximate $\cC(W)$ within $\epsilon$ in each coordinate.
\end{corollary}

We prove both corollaries in Section~\ref{sec:consequences}. For the interference and relay channels the strict-cut assertion also holds for vanishing maximal error and for zero error. For the compound channel it holds at both extremes, from average error with weak secrecy to zero error with perfect secrecy.

\subsection{Where the difficulty lies}

Consider two arrays $Y,Z$ indexed by the slots of a code block. A selection consists of two sets of positions $A,B$ of equal size, called masks. Suppose a receiver sees
\[
                   Z_B,\qquad p\oplus Y_A
\]
and wants the payload $p$. One simple code sets $Z_j=Y_{\pi(j)}$ and chooses the sets so that $\pi(B)=A$. A receiver that knows the reordering can then read the key $Y_A$ from $Z_B$.

The converse starts with a much weaker piece of information. Near the target rate, $Y$ has nearly full entropy and the two selected lists almost determine each other. We design the allowed selections so that, when the selection retains enough randomness, these facts force a common permutation of positions. Different types of slots will give different permutations of block time. Testing whether certain words in these permutations fix a point brings the subgroup tests of Bowen, Chapman, Lubotzky and Vidick~\cite{BCLV} and Bowen, Chapman and Vidick~\cite{BCV} into the coding problem.

\paragraph{The broadcast obstacle.}
With separate senders one can give the arrays to one sender and the choice of positions to the other. For a broadcast channel these decisions belong to the same encoder. It could use the positions themselves to convey information. It could also choose them as a function of the data, so that two experiments selecting different sets of positions see entirely different laws of the arrays.

The encoder specifies a public tag and hidden fields that together determine the positions. We check the hidden fields using longer auxiliary arrays. This forces the tag to retain nearly all its entropy conditional on the arrays. It also creates a problem. The extra values delivered to the receiver might themselves reveal the key.

We split the tag into two shares. The receiver sees both shares, but each indexes a separate part of the auxiliary array it reads. Fixing either share keeps the corresponding values unchanged while the primary selection varies. We use this freedom to show that the extra values supply very little information about the key once the other auxiliary array is given.

Finally, we fix a realization of the arrays and compare sublists by their description lengths. We combine different selections by unions and intersections and round the resulting map of subsets to one permutation, chosen before sampling the tag.

\paragraph{The relay obstacle.}
The relay observes the random array $Y$ as it is generated. To supply $Z$ it may read only the past. No permutation of a finite time interval sends every point strictly backwards. We add a generator so that each tested word has exponent sum zero. Every positive generator can now move one layer into the past, while the word as a whole stays in its original layer.

Section~\ref{sec:test} gives the reduction and states a selection lemma that separates the coding arguments from the combinatorics. Section~\ref{sec:broadcast} proves the broadcast result. Section~\ref{sec:two} treats relaying and one-sided interference. Section~\ref{sec:wire} uses secrecy constraints in different states to force the same conditional randomness as in the broadcast argument. Section~\ref{sec:lattice} constructs the selection rule and proves the lemma. Section~\ref{sec:consequences} gives the computational consequences.

\subsection{Related work}

For broadcast channels, Gohari, Liu and Nair~\cite{GLN} study computable characterizations for special classes. Huang, Liu and Liu~\cite{HLL} show that Marton's inner bound can be improved by coding over two uses. Salek and Smith~\cite{SS} give a stationary single-letter characterization with unbounded auxiliary alphabets. They show that even for the Blackwell channel the required cardinalities in their first characterization grow with accuracy, and ask for an effective state bound allowing dependence on the channel and accuracy. Corollary~\ref{co:salek} answers this question. More generally, a logical characterization can involve undecidable predicates, as illustrated by Li's first-order framework~\cite{LiLogic}.

For the relay model of Cover and El Gamal~\cite{CE}, even a relay that learns nothing about the message can help by describing the noise seen at the destination. El Gamal, Gohari and Nair~\cite{EGN} give strengthened cutset bounds. Ponniah~\cite{P} proposes a general characterization by three rates, and Shiu~\cite{Shiu} gives a counterexample to the first version. Our obstruction to effective evaluation is independent of the analysis of these formulas.

For the compound wiretap channel without transmitter state information, Bjelakovi\'c, Boche and Sommerfeld~\cite[Sec.~3.3]{BBS} give a regularized secrecy formula. Our result excludes an effective stopping rule for this regularization even when every state is deterministic.

Two earlier undecidability results illustrate the role of the model. Elkouss and P\'erez-Garc\'ia~\cite{EP} use probabilistic automata to prove noncomputability for point-to-point channels with finite memory. Li~\cite{LiNet} encodes finite group relations in the existence of an exact network code over some finite alphabet. Here the physical channel law is memoryless in each case, conditional on the fixed state in the compound problem. The reduction must work for arbitrarily long codes approaching a rate with vanishing error.

Xiao~\cite{Xiao} and Wang~\cite{Wang} also use finite permutations across channel uses in noncomputability results for quantum channels. Xiao varies sampling densities to recover matches from entropy estimates, and Wang encodes matches by Bell pairs. As in Xiao, we represent a point by a random identifier and a proper color, and test words by shifting a table of labels along a generator.

The classical matching lemma in Wang~\cite[Appendix~A]{Wang} is particularly relevant. Entropy estimates for independent Bernoulli samples and random linear hashes give a permutation depending on the two arrays. The resulting matching works even for subsets subsequently chosen using both arrays. In our setting the selections used in the initial entropy estimates can themselves depend on both arrays. What remains nearly uniform conditional on the arrays is the tag, which determines only part of the selection.

\paragraph{Interference channels.}
Nair, Xia and Yazdanpanah~\cite{NXY} ask for a computable characterization of the interference capacity region and show that the Han--Kobayashi region can be strictly smaller. Their examples have a clean link, $O_1=X_1$ after exchanging the user indices. Despite the separation for weighted rates, on that entire class the Han--Kobayashi region gives the sum capacity~\cite[Proposition~2]{NXY}. The distinction between an identity and a projection matters here. Our first sender supplies $(Y,Z)$ and its own receiver sees only $Y$. The sender can choose how $Z$ rearranges $Y$ across time without sacrificing any of its own rate.

The concurrent manuscript~\cite{FixedIC} gives a single deterministic two-user interference channel whose sum capacity and largest equal rate have the Turing degree of the halting problem for all three error criteria. This is stronger than uniform hardness for general interference channels. In its Section~6.1 both receivers see functions of both inputs. In particular the first output includes masks and a selector bit supplied by the second sender. Our interference result imposes the one-sided restriction $O_1=f(X_1)$.

Both constructions use a selected subword as a key for a payload. They couple masks, transfer unions and intersections, round by Fourier analysis and recover time permutations from rigid graphs. Sections~3--4 of~\cite{FixedIC} give a quantitative estimate for masks independent of the underlying arrays. Our selection lemma allows the masks to depend on the arrays. Its proof uses conditional description lengths and gives the asymptotic estimate needed for broadcast and secrecy codes.

\section{Testing a finite action}\label{sec:test}
\subsection{The undecidability input}

Write $[d]=\{1,\ldots,d\}$. A test consists of a nonempty finite set $S$, a finite set $D$ of reduced words in the free group on $S$, and a Boolean predicate $P$ on bits indexed by $D$. Permutations $\rho_s$ of a nonempty finite set $I$ define a left action, with $\rho(uv)=\rho(u)\rho(v)$. The test at $i$ is
\begin{equation}\label{test}
 P\big((\mathbf1_{\rho(w)i=i})_{w\in D}\big)=1 .
\end{equation}
\begin{lemma}[Finite-action gap]\label{gap}
From a Turing machine one can effectively construct a test such that if the machine halts, some finite action passes everywhere. Otherwise every finite action fails on at least a fraction $\gamma>0$ of its points, where $\gamma$ can depend on the machine.
\end{lemma}
\begin{proof}
By \cite[Theorem~2.31]{BCV} the machine gives a tailored game. In the halting case there is a perfect $Z$-aligned permutation strategy commuting along edges. In the other case the synchronous quantum value is at most $1/2$. If the maximum answer length is zero, enumeration of the sampler gives the value directly and we use a constant predicate with one generator.

For positive maximum answer length apply \cite[Definition~7.1 and Theorem~7.3]{BCLV}. A finitely described strategy of the subgroup test is the stabilizer of a uniform point of a finite action. Completeness gives such a strategy with perfect success in the halting case. In the other case success probabilities tending to one would, by soundness for this fixed game, give synchronous quantum strategies of value tending to one. Each challenge reads membership bits of finitely many words in the stabilizer. Take their union as $D$ and the conjunction of all positive-probability challenges as $P$. This preserves perfect success and can only decrease the success probability. The samplers run in bounded time, so one can expand all random tapes and list all challenges and queried words.
\end{proof}

\subsection{How we use the gap}\label{scheme}
For each model we construct a computable family of tables with an integer threshold $c$ for each table. The parameters are a power of two $q\ge2$ and a slot length $\ell$. For each $q$ a decidable cofinite set of lengths is used. We prove two implications.
\begin{enumerate}
\item A perfect action gives $F\ge c$ for every tested pair.
\item At fixed $q$, if $F\ge c$ for every tested length, then as $\ell\to\infty$ there are finite actions with failure fraction at most
\begin{equation}\label{err}
 \frac{1}{q}\sum_{w\in D}(|w|+1)+o(1).
\end{equation}
\end{enumerate}
In the nonhalting case choose $q$ large enough that the constant term in~\eqref{err} is below $\gamma$. Some tested pair then satisfies $F<c$. A semidecision of this strict inequality would semidecide nonhalting by dovetailing over all pairs. No estimate of $\gamma$ is needed.

The order of limits will be the same throughout. At each fixed table we can first choose codes arbitrarily close to the target and with arbitrarily small error. Fano's inequality gives $H(M\mid O^n)\le 1+p_e\log|\mathcal M|$ for a decoded message $M$ with alphabet $\mathcal M$. At a fixed table, rates with small error are bounded by the output alphabet via this same inequality. Thus even after multiplying by any weights fixed for this table we can make the Fano losses per use arbitrarily small. We choose one block of length $n\ge\ell$ for each table, then take $\ell\to\infty$ with $q$ fixed. In particular the alphabets of a given channel stay fixed throughout its coding problem.

\subsection{From words to selections}\label{rule}

We describe the information about a test that a single channel use will carry. Fix $q$ as above. Let $W_j$ be the reduced words of length at most $j$, let $L=\max(\{0\}\cup\{|w|:w\in D\})$, and write $e$ for the empty word. All products of words are freely reduced. Set $c_0=2|D|+1$.

A selection rule uses a finite tag alphabet $\mathcal T$ of size $R=2^h\ge c_0$, a function $u:\mathcal T\to[q]$, and a set $J$ of $r$ slots partitioned into sets $J_s$ indexed by the generators. A single input to the rule is a table
\[
      (t_w,c_w)_{w\in W_{L+1}},\qquad
      t_w\in\mathcal T,\quad c_w\in[c_0].
\]
We call $t=t_e$ the root tag and $u(t)$ its identifier. The remaining fields are hidden. The table is legal if its labels $v_w=(u(t_w),c_w)$ satisfy
\begin{equation}\label{local}
 P\big((\mathbf1_{v_w=v_e})_{w\in D}\big)=1 .
\end{equation}
There is no consistency requirement between different uses. In type $s$ the rule applies the same function $\alpha_s$ twice, once to the table up to length $L$ and once after shifting the indices on the right by $s$,
\begin{equation}\label{shiftedsets}
 A\cap J_s=\alpha_s\big((t_w,c_w)_{w\in W_L}\big),\qquad
 B\cap J_s=\alpha_s\big((t_{ws},c_{ws})_{w\in W_L}\big).
\end{equation}
Each function returns two distinct slots in $J_s$, so $|A|=|B|=k=2|S|$. On $n$ uses, $T$ denotes the root tag word and $A,B$ denote the corresponding subsets of $\Omega=[n]\times J$, each of size $nk$. We read subarrays in fixed orders. A slot contains $\ell$ bits unless specified otherwise.

\paragraph{Encoding an action.}
Suppose an action on $I$ passes~\eqref{test} everywhere. Color its points by $\chi:I\to[c_0]$ so that $i$ and $\rho(w)i$ have different colors whenever distinct, for each $w\in D$. The undirected constraint graph has maximum degree at most $2|D|$. For \emph{every} root tag word on $I$, fill the tables by
\begin{equation}\label{honest}
 t_w(i)=t(\rho(w)i),\qquad c_w(i)=\chi(\rho(w)i).
\end{equation}
The coloring ensures~\eqref{local} even when identifiers coincide. Since $\rho(ws)=\rho(w)\rho_s$, the shifted table at $i$ is the unshifted one at $\rho_s i$. Thus for every choice of the functions $\alpha_s$ we have
\begin{equation}\label{perfect}
 \pi(B)=A,\qquad \pi(i,j)=(\rho_s i,j)\quad(j\in J_s).
\end{equation}
The permutation depends only on the action. A decoder that knows the action, coloring and root tags can reconstruct both sets.

\paragraph{Recovering an action.}
The converse requires specially chosen functions. The next lemma is the common input to all four channel constructions.
\begin{lemma}[Selection lemma]\label{selector}
Given the test and $q$, one can effectively construct a selection rule with the following properties.
\begin{enumerate}
\item For every slot, some root tag forces $A$ to miss it for all choices of the hidden fields.
\item Fix this rule. For $n\ge\ell\to\infty$, let $Y,Z$ be random arrays of $\ell$-bit strings on $\Omega$ and $U$ any finite side information. Suppose a random word of legal tables satisfies
\begin{align}
 H(Y\mid U)&\ge nr\ell-o(n\ell),\label{full}\\
 H(T\mid Y,Z,U)&\ge nh-o(n),\label{tags}\\
 H(Y_A\mid Z_B,U)+H(Z_B\mid Y_A,U)&=o(n\ell).\label{match}
\end{align}
Then there are actions on $[n]$ with failure fraction bounded by~\eqref{err}.
\end{enumerate}
\end{lemma}

The selected lists in~\eqref{match} are random values. The masks may depend on the arrays, and the hidden fields may be deterministic given the arrays and tags. The two error scales matter. The tag deficit must be small per use, while the descriptions of the masks themselves cost only $O(n)$ bits and can be absorbed into the error in~\eqref{match}.

We prove Lemma~\ref{selector} in Section~\ref{sec:lattice}. If there is no legal input symbol, a decidable condition, we use singleton inputs and constant outputs with the same positive threshold. In the relay model we keep one fresh fair bit as the relay observation, and in the compound model we keep four states. By~\eqref{honest} this case arises only for a nonhalting machine.

\subsection{Coupling the tags}
The following estimate is used both to verify the hypotheses of the selection lemma and to prove it. Write $d_{\rm Ham}$ for the number of unequal coordinates.

\begin{lemma}\label{couple}
For a word $T$ of length $n$ over $R$ symbols and any finite $X$, there is a coupling to a word $\widehat T$ of independent uniform symbols, independent of $X$, with
\[
 \E d_{\rm Ham}(T,\widehat T)\le
 \sqrt{n(\ln 2)(nh-H(T\mid X))/2}.
\]
\end{lemma}
\begin{proof}
Given $X$ and both pasts, maximally couple the next actual symbol with law given $X$ and its own past to a uniform symbol. Pinsker's inequality bounds the squared mismatch probability by $\ln(2)/2$ times the relative entropy in bits to uniform. Apply Cauchy--Schwarz and the chain rule.
\end{proof}

\section{Broadcast channels}\label{sec:broadcast}

We prove part~\ref{itm:bc} of Theorem~\ref{main}. The intended code uses message~1 for two arrays $Y,U$, with permuted copies $Z,V$. Message~2 supplies the public fields and a payload. We must enforce this division of labor even though the encoder sees both messages.

There are two ways the encoder might evade the test. It could store information about message~2 in $Z,V$ without paying for it at receiver~1. To prevent this, receiver~1 occasionally sees a random linear combination of a slot and its purported copy. Alternatively the encoder could transmit information by changing the hidden fields that choose the slots. We check each hidden field by using it as an index into the longer array $U$. We call this check the audit.

\subsection{Two shares of the root tag}
Identify $\mathcal T$ with $\mathbb Z/R\mathbb Z$ by any bijection, and identify $[c_0]$ with a fixed subset of this group. In this section we use $T=(s_0,s_1)$ for the pair of public shares, and $t=s_0+s_1$ for the root tag in Lemma~\ref{selector}. The same letters denote words when we work over a block. For independent uniform shares, either share by itself leaves $t$ uniform. We will need this property even after fixing all four arrays.

For each $w\in W_{L+1}$ the encoder supplies three hidden symbols $\xi_{w,0},\xi_{w,1},\xi_{w,2}$ in the group. Decode them into a table by
\[
 t_w=\xi_{w,0}+\xi_{w,1},\qquad c_w=\xi_{w,2}-\xi_{w,0}.
\]
Require $t_e=t$, valid colors and~\eqref{local}. Equation~\eqref{shiftedsets} gives the two primary masks $A,B$.

The first two hidden symbols are meant to copy the two shares at the point reached by $w$. The third copies the first share with a color added. This permits a fixed translation of slots to implement the color, which need not be random. We use a group of $R$ audit slots indexed by $\mathbb Z/R\mathbb Z$ for each $(w,j)$, $j=0,1,2$. With $k'=3|W_{L+1}|$ groups this gives $r'=Rk'$ slots. Two audit masks $C,G$ each select one slot per group,
\begin{equation}\label{bc4}
 C(w,j)=\xi_{w,j},\qquad G(w,j)=s_{\iota(j)},\qquad
 \iota(0)=\iota(2)=0,\quad \iota(1)=1.
\end{equation}
Thus $C$ records every hidden symbol, while $G$ is completely public.

\subsection{The broadcast table and the target rates}

Denote the channel by $\mathcal W$. Fix an integer $\ell\ge2$, let $m_0=\ell^2$ and $\delta=\ell^{-4}$. A primary slot contains $\ell$ bits and an audit slot $m_0$ bits. Write $S_*$ for the bit length of $(Y,U)$, $d_*$ for the bit length of its selected slots and $B_*$ for the rate of the shares and payload,
\[
S_*=r\ell+r'm_0,\qquad d_*=k\ell+k'm_0,\qquad B_*=2\log_2 R+2d_*.
\]
The channel input consists of the above fields, four arrays
\[
X=(Y,Z,U,V),
\]
where $Y,Z$ are primary arrays and $U,V$ are audit arrays, and a free payload $p$ of length $2d_*$. Use fixed orders on all slots and groups. Put
\[
E=(Y_A,U_C),\qquad Q=(Z_B,V_G).
\]
Each list contains $d_*$ bits of selected values.

\begin{itemize}
\item Receiver 1 gets a coefficient list $\Theta$ and the $S_*$-bit word $W$ of all slotwise combinations $Y+\Theta Z$ and $U+\Theta V$. For a slot of length $\nu\in\{\ell,m_0\}$ work in $\mathbb F_{2^\nu}$. The coefficient is zero with probability $1-\delta$, otherwise uniform on the nonzero elements.
\item Receiver 2 gets $(T,Q,\Lambda,N)$. For each selected slot of length $\nu$ use a $2\nu$-bit payload symbol and an independent uniform coefficient in $\mathbb F_{2^{2\nu}}$. Use a fixed injection of the $\nu$-bit strings into that field, and form the corresponding symbol of $N$ as
  \[
p_j+\Lambda_j E_j.
\]
\end{itemize}
The coefficients are independent across slots, receivers and uses and independent of the input. The outputs are therefore
\[
 O_1=(\Theta,W),\qquad O_2=(T,Q,\Lambda,N).
\]
This is a finite rational channel. All field operations can be tabulated by finite search.

The two types of coefficients play different roles. A small probability $\delta$ of mixing at receiver~1 is enough to detect changes in the second array of a pair. At receiver~2, the much larger coefficient alphabet prevents the encoder from cancelling a selected value by correlating the payload with it.

Set
\begin{equation}
a=\ell^{10},\quad b=\ell,\qquad c=aS_*+bB_*-1.
\label{bc5}
\end{equation}
Use only $\ell$ satisfying
\begin{equation}
aS_*\delta/(2^\ell-1)<1/2.
\label{bc6}
\end{equation}
For fixed $q$ this excludes only finitely many $\ell$. The large ratio $a/b$ makes the loss at receiver~1 small compared with $\delta$ even if receiver~2 gains all $d_*$ extra bits of $Q$. Taking $b\to\infty$ makes a unit loss in the weighted objective negligible even on the scale of the tag entropy.

\subsection{Coding from a perfect action}

Fix a perfect action on $I$ and a coloring as in~\eqref{honest}. Use $I$ as the time coordinates of a block. Let message~2 specify every public share and payload. At time $i$ and for $i_w=\rho(w)i$, set
\[
 (\xi_{w,0},\xi_{w,1},\xi_{w,2})(i)
   =\big(s_0(i_w),s_1(i_w),s_0(i_w)+\chi(i_w)\big).
\]
These give exactly the tables in~\eqref{honest}. Take $Y,U$ as the input for message~1. Set $Z_{i,j}=Y_{\pi(i,j)}$ using~\eqref{perfect}. In group $(w,j)$ of the audit array put
\[
 V(i,w,j,x)=U\big(\rho(w)^{-1}i,w,j,x+\mathbf1_{j=2}\chi(i)\big).
\]
Both rearrangements are fixed independently of message~2. To verify the case $j=2$, take $i=\rho(w)i_0$. The public slot $s_0(i)$ of $V$ in group $(w,2)$ gives precisely the hidden slot $s_0(i)+\chi(i)$ of $U$ at $i_0$. Thus $Q$ is a reordering of $E$ known to receiver~2 from the public shares and the fixed code. Subtracting $\Lambda_j E_j$ in each position recovers the payload with zero error, giving rate $B_*$.

For receiver~1 take all slots of $Y,U$ independently uniform. Given the coefficients, the output map for each slot length has matrix $I+\operatorname{diag}(\Theta)P$ with $P$ a permutation matrix. Around each cycle a kernel vector satisfies $x_i=-\Theta_i x_{P(i)}$, indexing by the underlying permutation. Thus the nullity on that cycle is at most one field symbol. It is nonzero only if every coefficient is nonzero and their product has a prescribed value. Conditioning on all but one coefficient bounds this probability by $\delta/(2^\nu-1)$ for a cycle of $\nu$-bit symbols. The conditional output entropy for uniform inputs is the rank in bits, so the expected loss per use is at most $S_*\delta/(2^\ell-1)$. The channel to receiver~1 is independent of message~2. Coding over independent repetitions of this block therefore gives rates approaching
\[
 \left(S_*-\frac{S_*\delta}{2^\ell-1},\ B_*\right).
\]
By~\eqref{bc5}--\eqref{bc6}, $F_{\mathcal W}(a,b)>c$.

\subsection{The information in the two outputs}

We now analyze an arbitrary encoder. First we show that $Y,U$ have nearly full entropy and that all four arrays together carry little information about message~2. Then we show that the selected lists $E,Q$ almost determine each other. These two estimates will let us vary the hidden fields while keeping the arrays fixed.

Fix the test and $q$. Suppose $F_{\mathcal W}(a,b)\ge c$ for every $\ell$ satisfying~\eqref{bc6}. Let $\ell$ tend to infinity, with $n\ge\ell$ a block length chosen separately for each channel. From now on all random variables concerning the channel denote whole blocks unless a single slot is indicated. Let $M_1,M_2$ be the independent messages, let $M=M_2$, and let $I_i$ be the mutual information between message $i$ and its receiver's output. By the definition of the capacity region and Fano's inequality we can arrange that
\begin{equation}
a I_1+b I_2\ge n(aS_*+bB_*-2).
\label{bc7}
\end{equation}
Indeed each table and the weights are fixed while choosing a sufficiently accurate code. One may fix encoder and decoder randomness by averaging the sum of the two error probabilities. All constants implicit in $O(\cdot)$ below can depend on the fixed selector, not the codes. In particular selector indices alone always take $O(n)$ bits.

\paragraph{Recovering pairs of symbols at receiver 1.}

The coefficients are independent of the messages, so $I_1\le nS_*$ and $I_2\le n(B_*+d_*)$. By~\eqref{bc7},
\begin{equation}
\Delta_1=nS_*-I_1\le n(bd_*+2)/a=O(n\ell^{-7}),
\qquad I_2\ge n(B_*-2/\ell).
\label{bc8}
\end{equation}
We have $H(W\mid\Theta,M_1)\le\Delta_1$. Sample a second independent coefficient list and corresponding output on the \emph{same} arrays. The two outputs together recover both symbols on each slot where the coefficients differ. Each slot is recovered with probability at least $2\delta(1-\delta)\ge\delta$, independently of $(X,M_1)$. To see the entropy consequence, let $\mathcal D$ be the random set of these slots, $X_i$ the pair at slot $i$ and $W',\Theta'$ the second output and coefficients. Order all slots. By independence of the two coefficient lists from the input and by conditioning on more earlier symbols,
\begin{align*}
 2\Delta_1
 &\ge H(W,W'\mid M_1,\Theta,\Theta')\ge H(X_{\mathcal D}\mid M_1,\mathcal D)\\
 &\ge \sum_i\Pr\{i\in\mathcal D\} H(X_i\mid M_1,X_{<i})
 \ge \delta H(X\mid M_1).
\end{align*}
Also $H(W\mid\Theta)\ge I_1$ and, given the coefficients and $(Y,U)$, only slots with nonzero coefficients can contribute entropy to $W$. We obtain
\begin{equation}
H(Y,U)\ge nS_*-\Delta_1-n\delta S_*=nS_*-o(n),\qquad
I(M;X)\le H(X\mid M_1)=o(n).
\label{bc9}
\end{equation}
The last inequality uses independence of the two messages. It makes no assumption that the encoder treats them separately.

\paragraph{Preventing cancellation at receiver 2.}

For a single slot let $e$ range over a fixed set of $2^\nu$ elements of the field of size $2^{2\nu}$, let $p$ be an arbitrary element of that field, and let $\lambda$ be independent uniform. For any joint input law, including dependent $p,e$,
\begin{equation}
H(p+\lambda e\mid\lambda)\ \ge\
H(e)-\log_2(1+2^{-\nu}).
\label{bc10}
\end{equation}
To prove this, take an independent copy $(p',e')$ of the pair. At fixed $(p,e)$ the average over $\lambda$ of the probability mass assigned to the realized output is
\[
 \Pr\{p'+\lambda e'=p+\lambda e\mid p,e\}
 \le P_e(e)+2^{-2\nu},
\]
where $P_e$ denotes the marginal law of $e$. Indeed for $e'\ne e$ there is exactly one coefficient giving equality. Jensen's inequality for $-\log$ bounds the conditional output entropy below by $\E[-\log(P_e(e)+2^{-2\nu})]$. Its loss from $H(e)$ is at most
\[
 \E\log\left(1+\frac{2^{-2\nu}}{P_e(e)}\right)
 \le \log\big(1+2^{-2\nu}|\operatorname{supp}(e)|\big),
\]
as required.

Replace one component of $N$ at a time by the corresponding component of $E$ in the conditional entropy of the whole list, conditioning also on $(T,Q,M,\Lambda)$. For each replacement the current coefficient is independent of the remaining list, the input and all other coefficients. Applying~\eqref{bc10} conditionally and summing gives
\begin{equation}
H(T,Q,N\mid M,\Lambda)\ \ge\
H(T,Q,E\mid M)-o(n).
\label{bc11}
\end{equation}
There are just $n(k+k')$ replacements, each costing at most $\log_2(1+2^{-\ell})$.

The selected list $E$ has $nd_*$ bits. Even if selection is adaptive,
\begin{equation}
H(E\mid M)\ \ge\ H(Y,U\mid M)-n(S_*-d_*)-O(n)
\ \ge\ nd_*-O(n).
\label{bc12}
\end{equation}
Indeed specify the selections and the unselected symbols to complete the arrays, then apply~\eqref{bc9}. By~\eqref{bc8},~\eqref{bc11}, and $H(T,Q,N\mid\Lambda)\le nB_*+H(Q)\le n(B_*+d_*)$,
\[
H(E,Q\mid M)\le nd_*+o(n),\qquad H(Q)\ge nd_*-O(n).
\]
Indeed $I_2\le nB_*+H(Q)-H(E,Q\mid M)+o(n)$, and~\eqref{bc12} bounds the last entropy from below. Since $(E,Q)$ is a function of $X$ and $O(n)$ bits specifying the masks, $I(E,Q;M)\le I(X;M)+O(n)$. Thus $H(E,Q)\le nd_*+O(n)$, while each marginal has entropy at least $nd_*-O(n)$. Subtracting gives
\begin{equation}
H(E\mid Q)+H(Q\mid E)=O(n).
\label{bc13}
\end{equation}
The cost $O(n)$ is negligible for the primary slots. We still need finer control to recover the $O(n)$ bits of the public shares.

\subsection{The audit forces conditional uniformity}

Fix the arrays and the shares, and resample the hidden fields. If many of them change, receiver~2 must now account for many new audit slots in $E$ using only the short primary part of $Q$. The audit slots have length $\ell^2$, whereas the primary slots have length $\ell$. This disparity bounds the number of changes.

Formally, draw two copies of the fields from their conditional law given $(X,T)$, independently given this pair. Use primes for the second copy. The list $V_G$ is fixed in both copies. The combined lists $Q,Q'$ require at most $n(k'm_0+2k\ell)$ bits, so by~\eqref{bc13}
\[
H(E,E')\le n(k'm_0+2k\ell)+O(n).
\]
The pair $(E,E')$ includes both $Y_A$ and $U_{C\cup C'}$ once the masks are given. To complete $(Y,U)$ we need the masks, $n(r-k)$ primary slots and $nr'-|C\cup C'|$ audit slots. Thus
\begin{align*}
 nS_*-o(n)&\le H(Y,U)\\
 &\le H(E,E')+O(n)+n(r-k)\ell
       +m_0\big(nr'-\E|C\cup C'|\big),
\end{align*}
where the first line uses~\eqref{bc9}. Substituting $|C\cup C'|=nk'+|C\setminus C'|$ gives
\begin{equation}
m_0\,\mathbb E |C\setminus C'|\le nk\ell+O(n).
\label{bc14}
\end{equation}
Here $|C|=|C'|=nk'$ and $|C\setminus C'|$ is exactly the number of positions where the two hidden symbol lists $\xi,\xi'$ differ. Because $m_0=\ell^2$, this is $o(n)$ in expectation. Conditional independence gives
\[
H(\xi\mid X,T)=H(\xi\mid X,T,\xi')\le H(\xi\mid\xi')=o(n).
\]
Indeed, with $p_*=\E|C\setminus C'|/(nk')$, a description of the mismatch positions and changed symbols gives
$H(\xi\mid\xi')\le nk'[h_2(p_*)+p_*\log R]$ by concavity of the binary entropy $h_2$. Here $p_*\to0$ and $k',R$ are fixed.

Now $Q$ is determined by $X,T,\xi$. Even giving the second receiver $X$, its information about $M$ is bounded by
\[
I_2\le I(M;X)+H(T\mid X)+H(\xi\mid X,T)+2nd_*.
\]
Use independence of $\Lambda$ and bound the length of $N$ literally. Together with~\eqref{bc8} and~\eqref{bc9} this proves
\begin{equation}
H(T\mid X)\ge 2n\log_2 R-o(n).
\label{bc15}
\end{equation}
Since $(s_0,s_1)\mapsto(t,s_j)$ is bijective for $j=0,1$, the \emph{primary} tag word satisfies both
\begin{equation}
H(t\mid X,s_j)\ge n\log_2 R-o(n),\qquad j=0,1.
\label{bc16}
\end{equation}

\subsection{Removing the audit from the primary selections}\label{remove}

We still have to rule out a possibility left open by~\eqref{bc13}. The long list $V_G$ might supply all the information about $Y_A$. Write $G_j$ for the part of $G$ indexed by share $s_j$, for $j=0,1$. We claim
\begin{equation}\label{short}
 H(V_{G_j}\mid U)=o(n\ell)\qquad(j=0,1).
\end{equation}
The point of the split is that $V_{G_j}$ stays \emph{exactly} the same as we vary the other share, while the primary tag still ranges almost uniformly.

Fix $j$. Conditional on $(X,s_j)$ couple $R$ experiments. At each time independently distribute a uniformly shuffled list of all $R$ ideal tags across the experiments. In each experiment use the coupling of Lemma~\ref{couple} conditional on $(X,s_j)$ to obtain the actual primary tags, then sample all remaining fields from the conditional law. Each experiment has the original marginal, and by~\eqref{bc16} the expected number of mismatches in each is $o(n)$. Write $A_i,E_i,Q_i$ for the selections and lists of experiment $i$. At times without any mismatch every slot is missed by some tag, so
\[
 \E\big|\textstyle\bigcap_i A_i\big|=o(n).
\]
Let $J_0=V_{G_j}$, the same list in all experiments, and let $\mathcal D$ collect all their masks. We have $H(\mathcal D)=O(n)$. Put $\mathcal H=(U,\mathcal D)$. From $\mathcal H,Y_{A_i}$ one can form $E_i$, hence
\[
 H(J_0\mid \mathcal H,Y_{A_i})\le H(Q_i\mid E_i)=O(n)
\]
by~\eqref{bc13}. Also $nr\ell-H(Y\mid \mathcal H)=O(n)$ by~\eqref{bc9}.

If $C_1,C_2$ are any masks determined by $\mathcal H$, conditional entropy submodularity gives
\begin{align*}
 H(J_0\mid \mathcal H,Y_{C_1\cap C_2})
 &\le H(J_0\mid \mathcal H,Y_{C_1})+H(J_0\mid \mathcal H,Y_{C_2})\\
 &\quad + I(Y_{C_1\setminus C_2};Y_{C_2\setminus C_1}\mid \mathcal H,Y_{C_1\cap C_2}).
\end{align*}
Indeed expanding the right side minus the left gives the entropy of $J_0$ given $\mathcal H,Y_{C_1\cup C_2}$ plus the displayed mutual information further conditioned on $J_0$. For each realization of $\mathcal H$, bound the two disjoint lists by their lengths and lower-bound their joint conditional entropy by completing $Y$ literally on the other slots. Averaging bounds the displayed mutual information by $nr\ell-H(Y\mid\mathcal H)$. Iteration over the fixed number $R$ gives
\[
 H(J_0\mid U)\le H(\mathcal D)+O(n)+\ell\,\E\big|\textstyle\bigcap_i A_i\big|=o(n\ell).
\]
This proves~\eqref{short}. Only the length of a primary slot multiplies the number of missed positions.

Concatenating the two parts gives $H(V_G\mid U)=o(n\ell)$. Given $U,Z_B$, supply $V_G$ and use~\eqref{bc13} to recover $E$ with $O(n)$ further conditional entropy. Given $U,Y_A$, supply $C$ and use the reverse bound to recover $Q$. Thus
\[
 H(Y_A\mid U,Z_B)+H(Z_B\mid U,Y_A)=o(n\ell).
\]
Together with~\eqref{bc9} and~\eqref{bc16} this is exactly the hypothesis of Lemma~\ref{selector} for $Y,Z,U$ and primary tag $t$. Section~\ref{scheme} now proves part~\ref{itm:bc} of Theorem~\ref{main}.

\section{Strictly causal relaying and one-sided interference}\label{sec:two}

The relay model gives a direct way to separate the arrays from the selections. The source supplies the selections, and the relay observes an array of independent noise. Any relay policy produces a second array independent of the source word. The difficulty now lies in achieving the target rate under strict causality.

\subsection{Balancing the tested words}

Adjoin a generator $a\notin S$, put $S'=S\cup\{a\}$, and replace each tested word $w$ by $\iota(w)$ under the substitution
\[
\iota(s)=a^{-1}s,\qquad s\in S.
\]
This is injective by setting $a=e$. Write $D'=\iota(D)$ and use the same predicate with reindexed bits. Any action $\rho$ on $S'$ induces the original action with generators $\rho_a^{-1}\rho_s$, so the soundness gap is unchanged. Conversely one can take $\rho_a$ to be the identity. The point of the substitution is that every tested word has total exponent sum zero when every positive letter has weight one. Thus we can implement every positive generator with a delay and still test fixed points.

Build the selection rule for $S',D'$ with the reindexed predicate. The source input $X$ consists of a legal table and a free $k$-slot payload $p$. Take $\ell\ge1$. The relay input is an array $Z$ on $J$. At each use the channel draws a fresh uniform array $Y$ on $J$ independently of the past and both inputs. The relay observes $Y$. With bitwise addition modulo two, the destination output and the threshold are
\[
 O=(t,Z_B,p\oplus Y_A),\qquad c=h+k\ell .
\]

\subsection{Forwarding the preceding layer}

Take a perfect finite action $\sigma$ of $S$ on $I$, and set $\sigma_a=\mathrm{id}$. Choose a static coloring $\chi$ of $I$ with $2|D|+1$ colors separating $i$ and $\sigma(w)i$ whenever distinct, for each $w\in D$. This is possible by greedy coloring, as the undirected graph has degree at most $2|D|$.

On $\mathbb Z\times I$ use the permutations
\[
\lambda_g(t_0,i)=(t_0-1,\sigma_g i),\qquad g\in S'.
\]
Every positive letter moves one layer into the past. For every tested word,
\[
\lambda_{\iota(w)}(t_0,i)=(t_0,\sigma(w)i).
\]
Only layers $1,\ldots,d$ are physically used, one channel use for each point in a layer, with layers in increasing order. The source message is arbitrary tags throughout these layers and arbitrary payloads in layers $1,\ldots,d-1$. Set final-layer payloads to zero. Extend tags to all other layers by a fixed prearranged value, purely to specify the encoder's boundary convention.

At a used point $x=(t_0,i)$ put
\[
 t_w(x)=t(\lambda_w x),\qquad c_w(x)=\chi(\operatorname{pr}_I\lambda_w x).
\]
The balanced-word identity and the coloring give~\eqref{local} even at the boundary. The source knows all the tags and can use inverse letters in this encoding step. For every type $g$, selection $B$ at $x$ agrees in that type with selection $A$ at $\lambda_g x$ whenever the previous layer is used. This follows from~\eqref{shiftedsets} and $\lambda_{wg}=\lambda_w\lambda_g$.

In the first layer the relay sends a fixed array. Thereafter, in each slot $j$ of type $g$, the relay sends
\[
Z(x,j)=Y(\lambda_g x,j).
\]
This only accesses the completed preceding layer. In particular the relay never needs the current observation, the message, the tags, or an inverse move. The destination knows all the tags from its output, hence reconstructs all masks. For each of the first $d-1$ layers it reorders the $Z_B$ list from the next layer, type by type using the fixed bijections $\sigma_g$, to obtain the full $Y_A$ list needed for unmasking. This works for every noise realization. The rate is $\log_2 R+(1-1/d)k\ell$, proving achievability of $c$ in the limit.

\subsection{A loss bound for arbitrary relay policies}\label{relaybound}

For the converse fix any deterministic relay policy. The block arrays $(Y,Z)$ are independent of the source word $X^n$ because the relay sees only the noise. In particular the policy may combine all earlier observations in an arbitrary way. Random seeds may be fixed by averaging the error.

We record the estimate in a form that will also accommodate interference. Allow \emph{any} distribution of $(Y,Z)$ independent of $X^n$, and let $H_0$ denote entropy under this array law with the masks held fixed. Thus $\E H_0(Y_A,Z_B)$ averages over the random masks. Put
\[
 z=H(Z_B\mid T),\qquad
 D(C)=\ell|C|-H_0(Y_C),\qquad D_*=D(\Omega).
\]
The output entropy is at most $H(T)+z+nk\ell$. Given the source word, the payload and masks are fixed, so the conditional output entropy is
\[
 \E H_0(Y_A,Z_B)=nk\ell-\E D(A)+\E H_0(Z_B\mid Y_A).
\]
Consequently
\begin{equation}\label{loss}
\begin{aligned}
 n(h+k\ell)-I(X^n;O^n)+\E D(A)
 &\ge nh-H(T)+nk\ell-z\\
 &\quad+\E H_0(Z_B\mid Y_A).
\end{aligned}
\end{equation}
Each of the three losses on the right is nonnegative. For the relay $D_*=0$, so $D(A)=0$ and Fano gives the upper bound $C\le h+k\ell$.

Suppose the bound is attained for each $\ell$ at fixed $q$. Choose codes with the left side of~\eqref{loss} at most $n/\ell$. We have~\eqref{full} because $Y$ is uniform, and~\eqref{tags} by independence and the first loss, with $U$ constant. To see~\eqref{match}, note that
\[
 z\le H(B\mid T)+H(Z_B\mid B,T)\le nr+\E H_0(Z_B).
\]
This charges the hidden choice of $B$ its full bit cost. Hence $nk\ell-\E H_0(Z_B)=O(n)$ and
\[
 \E H_0(Y_A\mid Z_B)\le
 \E H_0(Z_B\mid Y_A)+nk\ell-\E H_0(Z_B)=O(n).
\]
Giving both masks costs at most $2nr$ additional bits in either direction. Thus the conditional entropies of the random lists also sum to $O(n)=o(n\ell)$.

Apply Lemma~\ref{selector} to the balanced test. Composing the resulting action with $\iota$ returns an action for the original test with the same failure fraction. Taking $q$ large enough for~\eqref{err} with $D'$ in place of $D$ proves part~\ref{itm:rc} of Theorem~\ref{main}. Achievability used zero error, so the strict-cut result holds also for maximal and zero error.

\subsection{Replacing the noise by an independent message}

We obtain the one-sided interference channel by letting a separate sender supply both arrays. The first receiver sees just $Y$. This changes the proof in one place. Near the sum-rate threshold we must now deduce that $Y$ has nearly full entropy.

Use the original test without balancing. The first input consists of two arrays $Y,Z$ on $J$. The second input is a legal table and a free payload $p$ of $k$ slots. These inputs range over a Cartesian product. The outputs and threshold are
\begin{equation}\label{ic}
 O_1=Y,\qquad O_2=(t,Z_B,p\oplus Y_A),\qquad c=r\ell+h+k\ell,
\end{equation}
with bitwise addition modulo two. Here $Z$ is hidden from the first receiver.

For a perfect action, use $I$ as block times. The first message supplies arbitrary $Y$ and the first sender sets $Z_{i,j}=Y_{\pi(i,j)}$ using~\eqref{perfect}. The second message supplies arbitrary tags and payloads. The second sender uses~\eqref{honest}. From the tags the second receiver computes the masks and reorders $Z_B$ to obtain $Y_A$. This attains $c$ with zero error.

For independent block inputs, write $I_i=I(X_i^n;O_i^n)$. In~\eqref{loss} use $X_2^n$ for $X^n$ and $O_2^n$ for $O^n$. Since $I_1=H(Y)=nr\ell-D_*$, we get
\begin{equation}\label{icloss}
 nc-I_1-I_2\ge (D_*-\E D(A))+(nh-H(T))+(nk\ell-z)+\E H_0(Z_B\mid Y_A).
\end{equation}
Entropy deficit increases under inclusion, so Fano gives $C_\Sigma\le c$. Under equality for every $\ell$ choose blocks making the left side at most $n/\ell$. The last three terms give~\eqref{tags} and~\eqref{match} exactly as in Section~\ref{relaybound}. It remains to bound $D_*$.

Order all $j\in\Omega$ and set $d_j=\ell-H(Y_j\mid Y_{<j})$. The chain rule gives $\sum_j d_j=D_*$ and $D(C)\le\sum_{j\in C}d_j$. Couple $T$ to independent uniform tags as in Lemma~\ref{couple}. At time $i$ with mismatch probability $a_i$, every slot is missed with probability at least $1/R-a_i$ by the first part of Lemma~\ref{selector}. Therefore
\[
 D_*-\E D(A)\ge\sum_j d_j\Pr\{j\notin A\}
 \ge D_*/R-r\ell\sum_i a_i.
\]
Since $\sum_i a_i=o(n)$, equation~\eqref{icloss} gives $D_*=o(n\ell)$, proving~\eqref{full}. The selection lemma and Section~\ref{scheme} prove part~\ref{itm:ic}, again including the maximal- and zero-error variants.

\section{Secrecy with four deterministic states}\label{sec:wire}

As in the broadcast problem, one encoder chooses both the arrays and the selection. Here we can force conditional randomness with deterministic outputs. The key is that the sender does not know the state. A decoder from one state and a secrecy constraint from another state apply to the same input word. Two states will limit the available private randomness, a third will force fresh tags, and the fourth will require the two selected lists to share that randomness.

Write $C_{\rm sec}$ for the capacity in Theorem~\ref{main}. We will achieve the threshold in the halting case with a finite zero-error block giving exactly the same eavesdropper law for every message in each state. Our converse allows average error and weak secrecy $I(M;Z_s^n)=o(n)$ in each state. It therefore also proves the assertion for the supremum of finite-block rates with zero error and perfect secrecy, since such blocks can be repeated independently.

\subsection{The four views}

Fix $q$ and $\ell\ge1$ with $2^\ell\ge r+2k$. Each use has the following inputs.

\begin{itemize}
\item two arrays $X,Y$ of $r$ slots each and two pads $C_0,C_1$ of $k$ slots each, all slots $\ell$ bits,
\item a free $h$-bit payload $p$, a legal table as in Section~\ref{rule} with root tag $t$ identified with an $h$-bit word.
\end{itemize}

Write $C=(C_0,C_1)$ and use the main outputs
\[
W_X=(X,C,p),\qquad W_Y=(Y,C,p).
\]
Include a constant label indicating the output type at the main receiver. In the four states the main and eavesdropper outputs are respectively
\begin{equation}
\begin{array}{c|c|l}
 &\text{main}&\text{eavesdropper}\\ \hline
0 & W_X & (C_0,t)\\
1 & W_Y & (C_1,t)\\
2 & W_X & (C_0,p\oplus t)\\
3 & W_Y & (t,X_A,Y_B).
\end{array}
\label{wt4}
\end{equation}
Selected values are transmitted in fixed order. All outputs are deterministic. The threshold is
\begin{equation}
c=(r+k)\ell+h.
\label{wt5}
\end{equation}

\subsection{Perfect secrecy from a perfect action}

Work over $\mathbb F_{2^\ell}$. There is a linear map
\[
L:\mathbb F_{2^\ell}^{r+2k}\longrightarrow\mathbb F_{2^\ell}^{r+k}
\]
such that any $r+k$ columns form a basis. Use a Vandermonde matrix on $r+2k$ distinct points. For each time the message supplies $r+k$ field elements and the payload $p$. Draw $(X,C)$ uniformly from the fiber of $L$ at those elements, independently between times. Any $k$ coordinates of this draw are jointly uniform independently of the message. Once they are specified, the other $r+k$ coordinates have a unique solution.

Use the time set $I$ of a perfect action and its permutation $\pi$ from~\eqref{perfect}. Draw a uniform tag word independently of the message and the fiber draws. Use the fields of~\eqref{honest}. Set $Y_j=X_{\pi(j)}$ for $j\in I\times J$. Either main-output type allows reconstruction of $(X,C,p)$ by the common decoder and hence of the message, without error.

The first two eavesdropper laws are independent of the message by the coordinate property. In the third, $p\oplus t$ is a uniform one-time pad output even given $C_0$ and the message. In the last, condition on the tag word. Then exactly $k$ coordinates of $X$ per time are selected. The list $Y_B$ is a fixed reordering of the same selected values. Thus the last output law also does not depend on the message. This proves perfect secrecy for every message distribution. Repetition, padding any residual times by a fixed legal input, gives rate~\eqref{wt5}.

\subsection{Pairing reliability and secrecy across states}

Allow average error and weak secrecy. For any fixed block use the same notation for whole words, writing $T$ for the tag word and $M$ for the uniform message. Since the encoder has no state information, all outputs in~\eqref{wt4} can be considered on \emph{the same input word}. Fano and secrecy can therefore be paired across different states. For example
\[
H(M)\le H(W_X\mid C_0,T)+o(n)\le nc+o(n),
\]
where the first inequality uses $I(M;C_0,T)=o(n)$ and $H(M\mid W_X)=o(n)$. This gives the asserted ceiling, also immediate for the perfect criterion.

Fix $q$. Suppose for every admissible $\ell$ the weak-secrecy average-error capacity reaches this ceiling. Let $\ell\to\infty$, choosing a code of length $n\ge\ell$ for each channel so that
\begin{equation}
H(M)\ge nc-o(n),\quad
H(M\mid W_X)+H(M\mid W_Y)=o(n),\quad
\max_s I(M;Z_s^n)=o(n).
\label{wt6}
\end{equation}
Here and below the errors are chosen separately for each finite table. In particular we can require the Fano and leakage terms per use to be at most $1/\ell$.

For $W=W_X,W_Y$ and $j=0,1$, pairing the corresponding main decoder with eavesdropper $j$ gives
\begin{equation}
nc-o(n)\le H(W\mid C_j,T)\le nc .
\label{wt7}
\end{equation}
Thus $H(C_0\mid C_1,T)\ge nk\ell-o(n)$ by the size of the rest of the list in~\eqref{wt7}. In particular $H(C_0\mid T)\ge nk\ell-o(n)$, and~\eqref{wt7} with $j=0$ now implies
\begin{equation}
H(W\mid T)\ge n(c+k\ell)-o(n).
\label{wt8}
\end{equation}
This is the full bit length up to $o(n)$.

Secrecy gives $H(C_0\mid M)\ge nk\ell-o(n)$. Since
\[
H(W\mid M)=H(W)-H(M)+H(M\mid W)\le nk\ell+o(n),
\]
and $C_0$ is part of \emph{both} words, we have
\begin{equation}
H(W_X,W_Y\mid M,C_0)=o(n).
\label{wt9}
\end{equation}
In particular $H(Y\mid W_X)=o(n)$ by decoding $M$ from $W_X$ and using~\eqref{wt9}. The common decoder sees only the main output.

Next,~\eqref{wt7} gives $H(p\mid C_0,T)\ge nh-o(n)$, hence $H(p\oplus T\mid C_0)\ge nh-o(n)$. By state 2 secrecy,
\[
nh-o(n)\le H(p\oplus T\mid M,C_0)
\le H(T)+H(p\mid M,C_0).
\]
The last entropy is $o(n)$ by~\eqref{wt9}. Thus $H(T)\ge nh-o(n)$. From~\eqref{wt8}, $I(T;W_X)=o(n)$, and we already know $H(Y\mid W_X)=o(n)$. Consequently
\begin{equation}
H(T\mid X,Y)\ge nh-o(n).
\label{wt10}
\end{equation}
This is why the additional masked-payload view matters. Uniformity of either array alone would not give this conditional tag bound.

Finally state 3 secrecy and~\eqref{wt9} imply
\begin{equation}
\begin{aligned}
H(X_A,Y_B\mid T)
&\le H(X_A,Y_B\mid M,T)+o(n)\\
&\le H(C_0)+H(W_X,W_Y\mid M,C_0)+O(n)\\
&\le nk\ell+O(n).
\end{aligned}
\label{wt11}
\end{equation}
The $O(n)$ term allows both mask lists to be specified literally. Constants can depend on the fixed selector. By~\eqref{wt8}, $H(X\mid T),H(Y\mid T)\ge nr\ell-o(n)$. Given the masks and the unselected entries, a selected list completes its respective array. Hence
\[
H(X_A\mid T), H(Y_B\mid T)\ge nk\ell-O(n).
\]
Together with~\eqref{wt11} and $H(T)\le nh=O(n)$ this gives
\[
H(X_A\mid Y_B)+H(Y_B\mid X_A)=O(n)=o(n\ell).
\]
All three requirements of Lemma~\ref{selector} with primary arrays $X,Y$ and constant $U$ hold.

The reduction of Section~\ref{scheme} proves part~\ref{itm:wt}.

\section{Proof of the selection lemma}\label{sec:lattice}

We now construct $\alpha_s$ in~\eqref{shiftedsets}. Its two output slots will be the endpoints of an edge. Under a uniform tag, the edge encodes a record of labels with probability $1-1/q$ and belongs to a rigid graph with probability $1/q$. These exceptional tags serve two purposes. They let us isolate arbitrary subsets of the block by combining different selections, and they identify the generator and time coordinate of each graph copy after a permutation has been found.

The strategy of transferring a lattice of masks and rounding it to a permutation is also used in~\cite[Secs.~3--4]{FixedIC}. There the arrays have a common law across choices of masks. Here the relevant common object will be a single realization of the arrays. Section~\ref{point} explains how to keep track of its information content.

\subsection{The graphs and the selection functions}\label{graphs}

A record is a tuple in $([q]\times[c_0])^{W_L}$. Its entries will be the labels $v_w$ from Section~\ref{rule}.

For each $s\in S$ construct a connected nonbipartite graph $G_s$ on two designated parts of size $m,m$. Take a power of two $m$ sufficiently large, in particular $m\ge 16$ and $m$ at least twice the number of records.

Number the generators $j=1,\ldots,|S|$. For generator number $j$, delete from $K_{m,m}$ the edges of a tree with a single branch vertex and three arms of lengths
\[
2,\quad 2j+4,\quad 2m-7-2j.
\]
Choose $m$ large enough that every last length is positive. There are $2m$ vertices. Two even arms and one odd arm give equal bipartition sizes. The trees are rigid and pairwise nonisomorphic by the arm lengths. The remaining cross-part graphs have $(m-1)^2$ edges and minimum degree at least $m-3$. Every two same-part vertices have at least $m-6$ common neighbors, so these graphs are connected. To form $G_s$, add $2m-1$ edges within the second part. Take the square of a cycle on the $m$ vertices (cyclic distances one and two) and remove one edge. The resulting graph has $m^2$ edges and contains a triangle by the common-neighbor bound.

Within the first part of each graph reserve a matching with one edge $d_s(v)$ per record $v$. Write $G_s^+$ for the graph enlarged by these edges. An injective edge-preserving map $G_s\to G_{s'}^+$ must be the canonical identification of copies of the very same type. Indeed equal vertex counts make it bijective. Opposite-part vertices of the target have at most $1+4=5$ common neighbors, whereas same-part vertices of the source have at least $m-6$. Thus the parts are respected up to interchange. The cross-part edge counts are equal, so it would give an isomorphism of the deleted trees. This forces the same type and the canonical map, as claimed.

Use the vertex sets of $G_s$ as the disjoint sets $J_s$, and take
\[
 \mathcal T=[q]\times[q]\times\prod_s E(G_s),\qquad
 t=\big(u(t),f(t),(h_s(t))_s\big).
\]
Since each graph has $m^2$ edges, $R=q^2m^{2|S|}$ is a power of two. Take $m$ large enough also that $R\ge c_0$. For the table $a=(t_w,c_w)_{w\in W_L}$ and the corresponding record $v=(v_w)_{w\in W_L}$, define $\alpha_s(a)$ to be the endpoints of
\begin{equation}\label{edges}
 \begin{cases}
 h_s(t_e)&\text{if } f(t_e)=1,\\
 d_s(v)&\text{otherwise}.
 \end{cases}
\end{equation}
We call the first kind of edge an anchor edge and the second a data edge. They belong to disjoint edge sets. In~\eqref{shiftedsets}, $A$ uses the same flag $f(t_e)$ in all types, while the type-$s$ part of $B$ uses $f(t_s)$ and the record $(v_{ws})_{w\in W_L}$.

Two properties hold regardless of the hidden fields.

\begin{enumerate}
\item Each slot is missed for at least two distinct tag values. Choose anchor mode and an edge missing it, with two choices of $u$.
\item For each slot $j$ there are two tags $\tau_j,\sigma_j$ such that the intersection of the corresponding selections is exactly $\{j\}$, for \emph{all} hidden fields. Use anchor mode for both. In its graph choose two distinct edges incident to $j$. In every other graph choose disjoint pairs of edges. Such choices exist by the minimum degree.

\end{enumerate}

The first property proves part~1 of Lemma~\ref{selector}. For part~2 we work at fixed test and $q$, with all constants allowed to depend on the resulting finite rule. The probability of an anchor tag under the uniform law is $1/q$.

\subsection{Descriptions with the arrays held fixed}\label{point}
If we simply conditioned on $Y,Z$, all selected lists would have entropy at most the cost of their indices. We need a way to keep charging for the actual string of values on an array, even as we vary the distribution of the indices.

Write $K(x\mid y)$ for the plain conditional Kolmogorov complexity of $x$ given $y$ on a fixed universal machine. We recall the counting argument for the complexity of pairs~\cite{Shen}. We supply common auxiliary data for the entire block, including the parameters, slot orders and finite conditional prefix-code tables specified below. These tables are fixed before any random variables are drawn. In particular, they need not be computable from a real-valued probability law. Only their existence matters.

For strings and tuples of polynomial length in $n$, we use
\begin{equation}\label{chain}
 K(x,y\mid z)=K(x\mid z)+K(y\mid x,z)+O(\log(n+2)).
\end{equation}

For the upper bound concatenate descriptions with their lengths. For the lower bound enumerate the distinct pairs with descriptions of length at most $h=K(x,y\mid z)$, dovetailing programs with the common data and $z$. If the fiber at $x$ has size between $2^j$ and $2^{j+1}-1$, specify $x$ by its index among first coordinates whose fiber reaches size $2^j$. There are fewer than $2^{h+1-j}$. Then specify $y$ by its index within the fiber. Describing $h,j$ and boundaries costs $O(\log(n+2))$. This proof is uniform in the common auxiliary data.

Expected complexity of any such string, with any random conditioning string, is at least the corresponding conditional entropy minus $O(\log(n+2))$. To see this, specify the length of a shortest program and its bits.

For a fixed finite list of random pairs $(L,D)$ we may also arrange
\begin{equation}\label{coding}
 \E K(L\mid D)\le H(L\mid D)+O(1)
\end{equation}
by including conditional Shannon codes in the common data. Indeed for each conditioning value the positive probabilities give prefix lengths $\lceil-\log p\rceil$. The lower estimate still holds with these data, since for fixed data a program specifies at most one output for each input. The length bound in~\eqref{chain} concerns the strings being described. The conditioning string can include an arbitrary value of $U$.

Write $K_U(x\mid y)=K(x\mid U,y)$ and, for $H=Y,Z$, put
\[
 D_H=(nr\ell-K_U(H))_+ .
\]
The literal description uses at most $nr\ell+O(\log(n+2))$ bits. Thus~\eqref{full} and the lower estimate give $\E D_Y=o(n\ell)$. For sets $C,E\subseteq\Omega$ put
\[
 d(C,E)=K_U(Y_C\mid Z_E)+K_U(Z_E\mid Y_C).
\]
Use~\eqref{coding} for the two directions of~\eqref{match}, including $U$ in the conditioning. Then $\E d(A,B)=o(n\ell)$.

By Lemma~\ref{couple} and~\eqref{tags}, couple $T$ conditional on $(Y,Z,U)$ to independent uniform tags with expected $o(n)$ mismatches. For each block choose one realization of $(Y,Z,U)$ for which
\begin{equation}\label{fixed}
 D_Y=o(n\ell),\qquad \E d(A,B)=o(n\ell),\qquad
 \E d_{\rm Ham}(T,\widehat T)=o(n)
\end{equation}
under the remaining conditional law. For example minimize the sum of the three nonnegative quantities divided by $n\ell,n\ell,n$, respectively. From here on the arrays are fixed. Only $U$ is supplied as side information to the programs. In particular none of the description lengths is recomputed with a new code table after this choice.

\paragraph{Intersections.}
We will repeatedly use the following description-length version of the entropy estimate in Section~\ref{remove}. For any target string $x$ of polynomial length and $J_1,J_2\subseteq\Omega$,
\begin{equation}\label{inter}
 K_U(x\mid H_{J_1\cap J_2})
 \le K_U(x\mid H_{J_1})+K_U(x\mid H_{J_2})+D_H+O(n).
\end{equation}

To see it, put $h=H_{J_1\cap J_2}$ and $h_i=H_{J_i\setminus J_{3-i}}$. In the following calculation suppress $U$. The chain rule~\eqref{chain}, and describing two strings separately, give
\[
\begin{aligned}
K(x\mid h)
&\le K(x\mid h,h_1)+K(x\mid h,h_2)\\
&\quad+K(h_1\mid h)+K(h_2\mid h)-K(h_1,h_2\mid h)+O(\log(n+2)).
\end{aligned}
\]
Indeed this reduces to $K(h_1,h_2\mid h,x)\le K(h_1\mid h,x)+K(h_2\mid h,x)+O(\log(n+2))$ after dropping the nonnegative $K(x\mid h,h_1,h_2)$. Bound the first two $h_i$ costs by their lengths. The joint cost is at least their total length minus $D_H+O(n)$, since one can encode $H$ by giving the two sets, $h$ and the complement literally, and this joint description. Repack using the sets to obtain~\eqref{inter}. In particular the estimate holds for sets selected after seeing both arrays.

\subsection{Transferring all subsets}\label{transfer}

Couple $R$ experiments by using at each time an independent uniform ordering of all tags as their ideal tags. In each experiment sample the actual selection word from its conditional law given its ideal word in~\eqref{fixed}. Each marginal is correct. Outside an expected $o(n)$ exceptional times all tags appear and the anchor edges cover every slot. Given $Z$ and all masks one can recover $Y$ by the descriptions of $Y_A$ from $Z_B$ and literal descriptions of any missed slots. Each mask costs $nr$ bits. By~\eqref{fixed} the expected additional cost is $o(n\ell)$, so some choice gives
\[
 K_U(Y)\le K_U(Z)+o(n\ell),\qquad D_Z=o(n\ell).
\]
For $\star\in\{\cup,\cap\}$ we have
\begin{equation}\label{lat}
 d(C_1\star C_2,E_1\star E_2)
 \le d(C_1,E_1)+d(C_2,E_2)+D_Y+D_Z+O(n).
\end{equation}
For unions give the masks, recover the two lists and merge. For intersections apply~\eqref{inter} to $Z$ with target $Y_{C_1\cap C_2}$. From $Z_{E_i}$, describe $Y_{C_i}$ and then restrict using the masks. Interchange $Y,Z$ for the other direction.

\paragraph{Synthesizing an arbitrary set.}

For every prescribed subset $C\subseteq\Omega$ we construct a coupled list of experiments, of length bounded only in terms of $r,R$, and a union of intersections of their $A$ sets which differs from $C$ on an expected $o(n)$ slots, uniformly in $C$.

For clarity we first design just the ideal tags. For each slot name $j\in J$, make $R$ groups of $2b_0$ experiments each, where $b_0=R(R-1)$. Write $A_{j,g,a}$ for the mask of experiment $a$ in group $g$ for name $j$. Our expression is
\[
 \widetilde C=\bigcup_{j\in J}\bigcup_{g=1}^R\bigcap_{a=1}^{2b_0}A_{j,g,a}.
\]
Use the following rule independently at each time $i$ and for each name $j$.

\begin{itemize}
\item If $(i,j)\notin C$, in each half of each group use a shuffled list with equal numbers of every tag.
\item If $(i,j)\in C$, choose a distinguished group uniformly from the $R$ groups. In this group use only $\tau_j$ in the first half and only $\sigma_j$ in the second half, from Section~\ref{graphs}. In each other group use in the first half a shuffled list with equal numbers of every tag other than $\tau_j$, and in the second half the analogous list omitting $\sigma_j$.

\end{itemize}
Each individual experiment has independent uniform tags across time, even for the fixed prescribed $C$. In the second case, for example, each first-half position gets $\tau_j$ with probability $1/R$ and every other tag with probability $(1-1/R)/(R-1)$. In a nondistinguished group the first half already forces empty intersection, since every slot can be missed by two distinct tags. In a distinguished group the intersection is exactly $\{j\}$ at that time. These statements use only the ideal tags and hold for any hidden fields compatible with them.

Sample the actual experiments from their ideal words as above. Then $\E|\widetilde C\triangle C|=o(n)$. Indeed an error requires a mismatch in at least one experiment at that time, and their number is fixed independently of $C,n,\ell$. Apply the same expression to their $B$ sets to obtain $\widetilde E$. Iterating~\eqref{lat} gives $\E d(\widetilde C,\widetilde E)=o(n\ell)$. Providing masks and the missing entries literally in each direction gives
\[
 \E d(C,\widetilde E)\le \E d(\widetilde C,\widetilde E)+\ell\,\E|C\triangle\widetilde C|+O(n)=o(n\ell).
\]
The bound is uniform because every experiment has the same marginal for every $C$. Choose one realization separately for each $C$. We have constructed $\phi:2^\Omega\to 2^\Omega$ with
\begin{equation}\label{map}
 \max_C d(C,\phi(C))=o(n\ell).
\end{equation}

\subsection{Rounding the map}\label{round}
For two sets on the same array,
\begin{align}
 \ell|E\triangle E'|&\le K_U(Z_E\mid Z_{E'})+K_U(Z_{E'}\mid Z_E)+2D_Z+O(n)\notag\\
 &\le d(C,E)+d(C,E')+2D_Z+O(n) \label{same}
\end{align}
for any $C$. Indeed, to describe $Z$, give $E,E'$, give all entries outside $E\setminus E'$ literally and use the first program to complete the array. Reverse the roles for the other difference. The second line follows by concatenating descriptions through $Y_C$. Similarly,
\[
 \ell\,\big||C|-|E|\big|\le d(C,E)+D_Y+D_Z+O(n)
\]
by giving one selected list literally and completing the other array. Put $N=nr$. By~\eqref{lat}--\eqref{same}, $\phi$ preserves cardinalities to within $o(N)$ and unions and intersections to within symmetric difference $o(N)$, uniformly over the arguments. For example $\phi(C_1)\cap\phi(C_2)$ and $\phi(C_1\cap C_2)$ both have distance $o(n\ell)$ from $C_1\cap C_2$ in~\eqref{same}. Applying these facts to $C,C^c$ gives complement preservation and hence preservation of symmetric difference to the same accuracy.

\paragraph{From linearity to a permutation.}
We apply the Fourier analysis of the linearity test~\cite{BCHKS} to each output bit. Regard subsets as vectors over $\mathbb F_2$. For each output coordinate $j$ write $f_j(C)=\mathbf1_{j\in\phi(C)}$. For independent uniform subsets $F,V$ of $\Omega$, let $\epsilon_j$ be the probability that $f_j(F+V)\ne f_j(F)+f_j(V)$. Then $\sum_j\epsilon_j=o(N)$. There is a parity $p_j(C)=\sum_{i\in D_j}\mathbf1_{i\in C}\pmod 2$ with $\Pr[f_j(F)\ne p_j(F)]\le\epsilon_j$. Indeed for $g=(-1)^{f_j}$ and normalized Walsh coefficients,
\[
1-2\epsilon_j=\mathbb E g(F)g(V)g(F+V)
=\sum_D\widehat g(D)^3\le\max_D\widehat g(D),
\]
by orthogonality and Parseval. Moreover the approximation holds in aggregate uniformly in $C$. More precisely,
\[
\max_C\sum_j\mathbf1_{f_j(C)\ne p_j(C)}=o(N).
\]
Indeed a disagreement at $C$ forces an addition error at $(C,F)$ or a disagreement at one of $F,C+F$. The expected sum of these three counts is $o(N)$ uniformly in $C$, since both $F$ and $C+F$ are uniform.

The parity map therefore approximately preserves intersections uniformly. If $|D_j|\ge 2$, the failure probability of
$p_j(F\cap V)=p_j(F)p_j(V)$
is at least $1/4$. Indeed the discrepancy is the nonzero bilinear form with all off-diagonal entries one on $D_j$, which is nonzero as a linear functional of $V$ for at least half of $F$. Thus such outputs are $o(N)$ in number. Empty $D_j$ occur only $o(N)$ times by applying the approximation to $\Omega$. After changing $o(N)$ outputs the parity map is therefore $C\mapsto \pi_0^{-1}(C)$ for a function $\pi_0:\Omega\to\Omega$. Its image misses $o(N)$ points, by testing cardinality preservation on the complement of that image. Redirect duplicate preimages to the missing points to obtain a permutation $\pi\in\Sym(\Omega)$.

We have $\max_C|\phi(C)\triangle\pi^{-1}C|=o(N)$. Now apply~\eqref{same} to $E=B,E'=\phi(A),C=A$ under the conditional law of~\eqref{fixed}. Using~\eqref{map} gives
\begin{equation}\label{pi}
 \E|\pi(B)\triangle A|=o(n).
\end{equation}
The permutation may depend on the fixed arrays, but it is chosen before sampling the tags and fields.

\subsection{Reading the generators from the permutation}

Call a copy of a single graph at a single time a graph block. Fix a $B$-side block $K$ of type $s$ and consider $J_*=\pi(K)$ in the $A$ array. Its $2m$ slots touch at most $2m$ time coordinates.

Call the block good if for every assignment of tags at those times with \emph{all} in anchor mode, the set $A\cap J_*$ pulls back to the endpoints of an edge of $G_s^+$ in $K$. This property makes no reference to the hidden fields. All but $o(n)$ blocks are good. To see this, for each bad block fix one witnessing assignment. Its probability under the independent ideal tags is at least $R^{-2m}$. If it occurs, either some touched tag disagrees with the actual tag, or $J_*$ contributes a disagreement to \eqref{pi}, since the actual $B$ always uses an edge of $G_s^+$. To sum these bounds, observe that the $J_*$ sets partition the slots, so one erroneous time tag affects at most $r$ blocks. The expected totals in \eqref{pi} and in the tag coupling are $o(n)$.

For a good block, $A\cap J_*$ has size two for every such anchor assignment. Vary the anchor edge in one touched $A$-side graph, holding all other choices fixed, even those at the same time. The indicator of $J_*$ on that graph has a constant sum over the endpoints of every edge. On a connected nonbipartite graph a binary indicator with this property is constant. A sum of one would give a bipartition. Thus $J_*$ contains either all or none of the slots of each graph. By its size it is exactly one whole graph. Its inverse image map under $\pi$ embeds that original graph into $G_s^+$, so the rigidity in Section~\ref{graphs} forces the same type and the canonical identification of its slots.

For each $s$ the resulting partial map on times is injective. Complete it arbitrarily to a permutation $\rho_s$ of $[n]$. By \eqref{pi}, for uniform $i$ independent of the selection word, the $B$ edge at $(i,s)$ agrees with the $A$ edge at $(\rho_s i,s)$ except with probability $o(1)$. In particular, outside those errors and the event $f(t(\rho_s i))=1$, equality of matching edges implies
\begin{equation}
v_{ws}(i)=v_w(\rho_s i)\quad\text{for all }w\in W_L.
\label{shift}
\end{equation}
The exceptional probability is at most $1/q+o(1)$, by the tag coupling. This bound is for each generator separately and requires no independence of the hidden fields.

For any word $w$ of length at most $L$,
\begin{equation}
\Pr\{v_w(i)\ne v_e(\rho(w)i)\}\le |w|/q+o(1).
\label{word}
\end{equation}
Strip one last letter at a time. For a positive letter use \eqref{shift}. For $w=w's^{-1}$ apply \eqref{shift} with index $w$ at the time $\rho_s^{-1}i$ to obtain $v_w(i)=v_{w'}(\rho_s^{-1}i)$ off the same size exceptional set. At every step the transformed point is still uniform and independent of the selection word. Use the union bound.

For $w\in D$, on a true fixed point outside the exceptional event of \eqref{word}, we have $v_w(i)=v_e(i)$. On a nonfixed point, equality of the labels $v_e(\rho(w)i)$ and $v_e(i)$ requires equality of their first components. Under the ideal tags the probability of such a collision together with nonfixity is at most $1/q$. For actual tags it is at most $1/q+o(1)$, since both the initial and transformed point are uniform. Here we use that the permutations were fixed before drawing the tags. No randomness or correctness is required of the second components of the labels.

By~\eqref{local}, the union bound over $D$ gives~\eqref{err}. The test on actual stabilizers depends only on the point, so averaging over the selections leaves its failure fraction unchanged. This proves Lemma~\ref{selector} and completes the proof of Theorem~\ref{main}.\hfill$\square$

\section{Approximation and effective bounds}\label{sec:consequences}

\subsection{Stationary broadcast encoders}

\begin{proof}[Proof of Corollary~\ref{co:salek}]
Salek and Smith~\cite[Secs.~IV-C and VIII]{SS} show that an effective state bound would yield an approximation algorithm. We recall their argument for support values. A forward law is
\[
 p(s)p(u)p(v)E(x,s'\mid s,u,v)W(y,z\mid x),\qquad S\overset{d}=S'.
\]
Use at most $s$ states and at most $|\mathcal X|$ symbols each for $U,V$. Iterating the law with fresh independent inputs gives a stationary process. The region $\cC_s$ consists of the rectangles with upper corners
\[
 \lim_{m\to\infty}m^{-1}\big(I(U^m;Y^m),I(V^m;Z^m)\big)
\]
over these laws. Salek and Smith obtain $\cC(W)=\overline{\bigcup_s\cC_s}$.

For any observation process $O$ among $Y,(U,Y),Z,(V,Z)$, the past and future are conditionally independent given the boundary state. Hence $0\le H(O^m)-m h(O)\le\log s$, where $h(O)$ is its entropy rate. Indeed the difference equals the mutual information of the block with the infinite past by stationarity and the entropy chain rule. Subtracting two such remainders and using the independent inputs bounds each coordinate error at length $m$ by $(\log s)/m$.

For fixed $s,m$ the padded forward laws form a compact semialgebraic set over the rationals. The block probabilities are polynomials in the law parameters. As in~\cite[Sec.~IV-C]{SS}, uniform polynomial approximation of $-x\log x$ and quantifier elimination over the reals give effective weighted maxima at length $m$. The preceding error bound then makes support values of $\cC_s$ computable uniformly in $s,W$ and the weights.

If the requested bound existed, choose its accuracy smaller than half the target support error divided by $a+b$. The regions are nested, so computing the support at the returned bound to half the target error would approximate $F_W(a,b)$. This contradicts Theorem~\ref{main}.
\end{proof}

\subsection{The computational degree}

\begin{proof}[Proof of Corollary~\ref{co:degree}]
Given an oracle for approximation, run the machine and the search for a strict loss in Section~\ref{scheme} in parallel. For each tested pair try successively smaller positive tolerances until the estimate plus its tolerance is below the threshold, dovetailing all these computations. Exactly one of halting and a certified strict loss eventually occurs. An oracle for either two-message region suffices for its corresponding search, since support in a direction $v$ changes by at most $\|v\|_2$ times the Hausdorff distance.

For the converse reduction, we describe effective lower approximations. In the two-message models take any block length $n$, independent finite random variables $U_1,U_2$, and deterministic encoders of the block, separate for interference and joint for broadcast. Include the rectangle
\begin{equation}\label{rectangle}
 0\le R_i\le n^{-1} I(U_i;O_i^n),\qquad i=1,2.
\end{equation}
The closure of their union is the capacity region. Indeed Fano gives one inclusion by taking $U_i$ to be the messages. For the other, use independent random codebooks with independent letters of laws $P_{U_i}$ across repeated blocks. At each receiver, averaging over the other codebook and message gives exactly the memoryless marginal channel from its own input. The ordinary random coding bound thus makes the expected sum of errors tend to zero for rates below the two bounds. A zero-rate user may use a single randomly generated word. Fixing both codebooks and taking closure proves the claim.

Rational input laws suffice by continuity, so we can enumerate a dense set of rational inner points, including points on the axes by setting either rate to zero. A halting oracle can tell whether there exists a point of this enumeration outside any given finite union of closed rational balls. Taking longer finite prefixes until the balls of the desired radius around them cover the enumeration gives the required approximation, by compactness.

For a relay channel with law $K(o,y\mid x,z)$, fixing a block policy $f_i(y^{i-1})$ gives the channel
\[
 K_f(o^n\mid x^n)=\sum_{y^n}\prod_{i=1}^n K(o_i,y_i\mid x_i,f_i(y^{i-1})).
\]
Capacity is the supremum of $I(X^n;O^n)/n$ over these policies, block lengths and rational input laws. Fano gives the upper bound, and resetting the relay at block boundaries realizes the memoryless channel $K_f$.

Finally, for a compound channel without state information at the encoder, the formula of~\cite[Sec.~3.3]{BBS} gives
\[
 C_{\rm sec}=\sup_{n,U\to X^n\to(Y_s^n,Z_s^n)_{s}}
 \frac{\min_s I(U;Y_s^n)-\max_s I(U;Z_s^n)}{n}.
\]
Here $Y_s,Z_s$ are the main and eavesdropper outputs and only their individual conditional marginals matter. The supremum form follows by concatenating independent blocks, which makes the optimized numerator superadditive. Enumerate finite auxiliaries and rational laws of $(U,X^n)$. For both scalar problems a halting oracle decides whether an enumerated value exceeds a given rational, so bisection from the output alphabet bound suffices.

To reduce arbitrary accuracy to error one, group $d$ identical parallel copies into one use. This multiplies all rates and regions by $d$. Serialization gives one inclusion. For a relay, the serialized policy ignores observations within the current group. For the other inclusion run $d$ independent codes in parallel, with the relay running $d$ policies. The compound state is the same on every copy, so the number of states is unchanged and the leakages add. For fixed $d$ all error probabilities still tend to zero. Dividing an estimate by $d$ gives error at most $1/d$.
\end{proof}

The broadcast region with an additional independent common message has the same obstruction. Its support in direction $(a,a,b)$ in common-first order equals $F_W(a,b)$ by merging the common and first private message in one direction and using a trivial common message in the other.

Theorem~\ref{main} also excludes a computable bound on the block length sufficient for the best terms up to that length in the relay and compound wiretap formulas above. At fixed length the relay policy set is finite. For the secrecy formula a finite mixture need preserve only the input law and the averaged conditional output entropies for all main and eavesdropper channels. With $d$ states, Carath\'eodory's theorem thus allows $|\mathcal X|^n+2d$ auxiliary letters. Both fixed-length optimizations are effective on compact simplices.


\begin{thebibliography}{99}
\bibitem{BCHKS} M. Bellare, D. Coppersmith, J. H\aa stad, M. Kiwi and M. Sudan.
\href{https://cseweb.ucsd.edu/~mihir/papers/linearity.pdf}{Linearity testing in characteristic two}.
\emph{IEEE Trans. Inform. Theory} 42 (1996), 1781--1795.
\bibitem{BBS} I. Bjelakovi\'c, H. Boche and J. Sommerfeld.
Secrecy results for compound wiretap channels. \arxiv{1106.2013v2}.
\bibitem{BCLV} L. Bowen, M. Chapman, A. Lubotzky and T. Vidick.
The Aldous--Lyons conjecture I: Subgroup tests. \arxiv{2408.00110v1}.
\bibitem{BCV} L. Bowen, M. Chapman and T. Vidick.
The Aldous--Lyons conjecture II: Undecidability. \arxiv{2501.00173v1}.
\bibitem{CE} T. M. Cover and A. El Gamal.
Capacity theorems for the relay channel.
\emph{IEEE Trans. Inform. Theory} 25 (1979), 572--584.
\bibitem{FixedIC}
\emph{A two-user interference channel with noncomputable capacity}.
Manuscript, 15 December 2026.
\href{https://github.com/devinokeefe/information-theory/tree/123864da098141128e614c869d8b89d24e6141cc/papers/interference-channel}{GitHub, devinokeefe/information-theory}.
\bibitem{EGN} A. El Gamal, A. Gohari and C. Nair.
A strengthened cutset upper bound on the capacity of the relay channel and applications. \arxiv{2101.11139v3}.
\bibitem{EP} D. Elkouss and D. P\'erez-Garc\'ia.
Memory effects can make the transmission capability of a communication channel uncomputable. \arxiv{1601.06101}.
\bibitem{GLN} A. Gohari, Y. Liu and C. Nair.
The capacity region for classes of sum-broadcast channels. \arxiv{2606.12839v1}.
\bibitem{HLL} M. Huang, Y. Liu and Y. Liu.
Sub-optimality of Marton's inner bound for the two-receiver broadcast channel. \arxiv{2608.19869v1}.
\bibitem{LiLogic} C. T. Li.
First-order theory of probabilistic independence and single-letter characterizations of capacity regions. \arxiv{2108.07324v1}.
\bibitem{LiNet} C. T. Li.
Undecidability of network coding, conditional information inequalities, and conditional independence implication. \arxiv{2205.11461v3}.
\bibitem{NXY} C. Nair, L. Xia and M. Yazdanpanah.
Sub-optimality of the Han--Kobayashi achievable region for interference channels. \arxiv{1502.02589v1}.
\bibitem{P} J. Ponniah. The capacity of the relay channel. \arxiv{2609.15709v2}.
\bibitem{SS} F. Salek and G. Smith.
A single-letter characterization of the broadcast channel capacity region. \arxiv{2612.20853v1}.
\bibitem{Shen} A. Shen.
Around Kolmogorov complexity: Basic notions and results. \arxiv{1504.04955v1}.
\bibitem{Shiu} C. H. M. Shiu. Counterexample to a proposed capacity characterization of the relay channel. \arxiv{2609.18727v1}.
\bibitem{Wang} J. Wang. Noncomputability of quantum, private and classical capacities.
\href{https://hexagonmath.org/abs/2612.02176v1}{Hexagon 2612.02176v1}.
\bibitem{Xiao} M. Xiao. The uncomputability of quantum capacity. \arxiv{2612.19998v1}.
\end{thebibliography}
\end{document}